\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,txfonts,indentfirst}
\usepackage[a4paper,textwidth=15cm,textheight=23.5cm,headheight=15pt,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{fancyhdr,xcolor}
\definecolor{ink}{RGB}{17,67,122}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,hyperfootnotes=false,
pdfauthor={Ziming Wang},linktoc=all,pdftitle={A finite contact criterion for bilinear restriction}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}

\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]\emergencystretch=1em

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\ind}{\mathbf 1}

\newcommand{\eps}{\varepsilon}
\title{\bfseries A finite contact criterion for bilinear restriction}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}\date{}
\begin{document}
\maketitle
\vspace{-1.1em}
\thispagestyle{plain}
\begingroup
\renewcommand*\thefootnote{}
\endgroup
\begin{abstract}
We characterize the pairs of interior points on smooth surfaces in
$\R^3$ for which the product of two Fourier extensions maps
$L^2\times L^2$ locally in frequency to some $L^p$ with $p<2$.
The normals must be independent, both surfaces must have finite
order of contact with their tangent planes, and at least one must
have finite order of contact along the common tangent line.
The same criterion holds for transverse hypersurfaces in higher
dimensions. We give a test on measurable sets for the corresponding
estimate when a smooth cutoff multiplies the convolution before
Fourier transformation. We also determine the sharp local range
for transverse cylinders in three dimensions.
\end{abstract}
\begingroup\small\tableofcontents\endgroup
\clearpage

\section{Introduction}
\subsection{Background and motivation}
Let $S_1,S_2$ be smooth compact embedded hypersurfaces in $\R^d$,
$d\ge3$, possibly with smooth boundary. Write $\sigma_i$ for
surface area and
$$
 E_i f(X)=\int_{S_i} e^{-2\pi i X\cdot x} f(x)\,d\sigma_i(x).
$$
For a fixed smooth compactly supported function $\rho$ on $\R^d$
set
\begin{equation}\label{eq:op}
        T_\rho(f,g)=\widehat{\rho\, (f\sigma_1*g\sigma_2)} .
\end{equation}
Bourgain \cite[p.~41]{Bo} asked which surfaces admit a localized
estimate below two for the convolution square of an $L^2$ density.
We take the cutoff in the sum variable, as in \eqref{eq:op}.
The short Fourier accent in the printed question could leave its
scope unclear. The passage from (100) to (101) in
\cite[p.~14]{BoPre} uses separation of the two angular variables
on the cone. A cutoff on the sum produces precisely this
separation. Section~\ref{sec:cone} gives the calculation and
explains how placing the cutoff on the transform changes the
estimate. Our results concern the existence of an exponent for
a given surface and cutoff. We also give a quantitative
criterion in dimension three for cutoffs approaching a closed set.

For separated sectors of the cone, Wolff \cite{Wo} obtained
the sharp open range and Tao \cite{Tao} obtained the endpoint.
Bejenaru \cite[Theorem~1.1]{Be} gives the range
$p>(d+2)/d$ up to two for transverse hypersurfaces under a
condition on the shape operators. Candy \cite[Theorem~1.2]{Ca}
obtains mixed norms under hypotheses including a first-order
separation of gradients along the intersection on each side.
Bejenaru and Chan \cite[Theorem~1.4]{BC} allow small positive
curvature parameters. Their condition (1.10) still requires
a lower bound for each shape operator in the common tangent
directions. For restriction to finite type models see \cite{BMV}.
Here we ask for the existence of one exponent $p<2$, which may
depend on the surfaces. This allows the relevant second derivatives
to vanish on both sides. The two derivatives of first nonzero
order may have very different orders, and one common tangent
restriction can even be identically flat.

\subsection{Main results}
At an interior point $x_i$ write $S_i$ in tangent coordinates as
$$
       x_i+u+h_i(u)n_i,\quad u\in n_i^\perp ,
       \quad h_i(0)=0,\quad Dh_i(0)=0 ,
$$
where $n_i$ is a choice of unit normal. Say that $h_i$ has
finite contact on a subspace $V\subset n_i^\perp$ if
$h_i|_V$ has a nonzero derivative of some finite order at zero.
All norms of data below use surface measure.

\begin{theorem}\label{th:local}
Let $n_1,n_2$ be linearly independent at $x_1,x_2$, and
let $V=n_1^\perp\cap n_2^\perp$. There are neighbourhoods of
these points and an exponent $1<p<2$ such that
\begin{equation}\label{eq:local}
             \|E_1 f\,E_2 g\|_p\le C\|f\|_2\|g\|_2
\end{equation}
for all data supported in the respective neighbourhoods if and
only if both of the following hold.
\begin{enumerate}
\item Each $h_i$ has finite contact on its whole tangent space.
\item At least one $h_i$ has finite contact on $V$.
\end{enumerate}
In dimension three, linear independence of the two normals is
itself necessary for \eqref{eq:local}.
\end{theorem}

For real analytic surfaces in $\R^3$ the two conditions exclude
a plane patch through either point and simultaneous line segments
in the common tangent direction through the respective points.
In higher dimensions the common restriction refers to the full
$(d-2)$-plane. In particular, the second condition asks for only
one direction in this plane with a nonzero Taylor coefficient.
When $d>3$ we do not exclude parallel normals in general.
For instance Stein--Tomas and H\"older give a bound at
$p=(d+1)/(d-1)<2$ for two copies of the sphere.

\medskip
\noindent\textit{A test on sets.}
At a point of the sum set where $\rho$ does not vanish, localizing
the two inputs sufficiently tightly gives the same estimate with or
without $\rho$. In one direction convolve with $\widehat\rho$.
In the other use the Fourier transform of $\chi/\rho$, where
$\chi$ is smooth, equals one on the sum of the small patches and
is supported where $\rho\ne0$. Thus Theorem~\ref{th:local}
answers the local question in three dimensions. The next result
deals also with pairs near the zeros of the cutoff.

\begin{theorem}\label{th:global}
For $d\ge3$ the following are equivalent, without any assumption
on the normals.
\begin{enumerate}
\item For some $1<p<2$,
$\|T_\rho(f,g)\|_p\le C\|f\|_2\|g\|_2$.
\item For some $0<\eta<1/2$, all measurable sets $A_i\subset S_i$
and all Borel sets $D\subset\R^d$ of finite measure satisfy
\begin{equation}\label{eq:test}
 \int_{A_1\times A_2}|\rho(x+y)|\ind_D(x+y)
         \,d\sigma_1(x)d\sigma_2(y)
 \le C\sqrt{|A_1||A_2|}\, |D|^{1/2+\eta}.
\end{equation}
\end{enumerate}
Here $|A_i|=\sigma_i(A_i)$. If $S_1=S_2$ the first condition
can be replaced by the estimate for $T_\rho(f,f)$ alone.
\end{theorem}

This criterion uses only the mass of pairs whose sum lies in a
set. It requires no prior absolute continuity of the convolution.
Corollary~\ref{cor:cycle} gives a further equivalent condition
involving just one target set and an even cycle of additions.
It is enough to test finite unions of rational boxes in fixed
coordinate charts and in the target. Indeed approximate the
input sets in measure. For an open target set take increasing
finite unions of boxes, then use outer regularity of Lebesgue
measure for an arbitrary Borel target.
The final assertion follows from symmetric bilinear polarization,
after normalizing the two inputs separately.

\begin{corollary}\label{cor:avoid}
Let $d=3$ and let $Z\subset\R^3$ be closed. For every pair
of compact subpatches of the interiors and every smooth cutoff
supported off $Z$, there is an estimate as in
Theorem~\ref{th:global}(1) on those subpatches if and only if
every pair of interior points with sum outside $Z$ satisfies
the transversality and two contact conditions of
Theorem~\ref{th:local}.
\end{corollary}

\begin{proof}
For necessity choose a cutoff equal to one near the sum.
For sufficiency cover the compact set of relevant pairs by
finitely many product neighbourhoods on which \eqref{eq:local}
holds. Add the open set where the sum misses the support.
Use a partition of each input into sets of diameter sufficiently
small for the product cover and take the largest of the finitely
many exponents, using the trivial $L^\infty$ bound. Convolution
with $\widehat\rho$ gives the conclusion.
\end{proof}

\subsection{Organization}
Section~\ref{sec:positive} derives contact from tests on small
patches. Sections~\ref{sec:three} and~\ref{sec:fibres} prove the
converse with quantitative constants. Our main analytic input is the trilinear restriction theorem of
Bennett, Carbery and Tao. We use Theorem~1.16 of \cite{BCT}
in dimension three and the three-input estimate in Section~5
of the same paper in higher dimensions. If three significant pieces have independent
normals, this estimate combines with a linear decay estimate on
one of the two surfaces. Otherwise the significant normals lie near
a common two-plane. We show that a fibre of addition spends little
measure where this can happen, by differentiating the equations
of the fibre in a common tangent direction. For the global test
\eqref{eq:test}, small sets force quantitative contact, while the
gain in the measure of a support controls pairs with nearly parallel
normals. In the last section we compute the full local range for
two transverse cylinders.

\subsection{Notation}
We use $\widehat\nu(X)=\int e^{-2\pi i X\cdot z}\,d\nu(z)$.
A tangent space is translated to the origin when used as a
vector space. The norm of a wedge of vectors is the volume of
their parallelepiped. In $A\lesssim B$ the implicit constant may
depend on fixed charts, the dimension and fixed exponents.
We write $A\sim B$ if both inequalities hold. Letters $c,C$
denote positive constants whose values may change.

\section{Consequences of the set inequality}\label{sec:positive}
We can normalize $|\rho|\le1$. All polynomial bounds below use
fixed smooth charts on the compact surfaces, extended across
their boundaries. The notation $\lesssim$ permits constants
depending on the surfaces, cutoff and fixed exponents. Powers
denoted by $C$ can increase from line to line.

\subsection{A positive convolution estimate}
If Theorem~\ref{th:global}(1) holds, the inverse
Hausdorff--Young inequality puts
$\rho( \ind_{A_1}\sigma_1 * \ind_{A_2}\sigma_2)$ in $L^{p'}$
with norm at most $C\sqrt{|A_1||A_2|}$. Its variation is the
same convolution multiplied by $|\rho|$.
H\"older gives \eqref{eq:test} with $\eta=1/p-1/2$.

Conversely assume \eqref{eq:test}. Set
$\nu=\ind_{A_1}\sigma_1*\ind_{A_2}\sigma_2$ and $P=|A_1||A_2|$.
Testing null sets shows that $|\rho|\nu$ has a density.
Testing superlevel sets puts it in weak $L^q$ with norm
at most $C\sqrt P$, where $1/q=1/2-\eta$.

On a layer $a/2<|\rho|\le a$, $a=2^{-j}$, $j\ge0$, the restricted
density also has $L^1$ norm at most $aP$. Integrating the distribution
bound $\min\{aP/\lambda,(C\sqrt P/\lambda)^q\}$ on the two sides of
its crossing gives an $L^2$ bound
$C_\eta(aP)^\theta(\sqrt P)^{1-\theta}$,
where $\theta=(1/2-1/q)/(1-1/q)>0$.
Choose $0<\eps<\theta/2$. Multiplication by $(a/2)^{-\eps}$
and summation give
\begin{equation}\label{eq:positive}
              \||\rho|^{1-\eps}\nu\|_2
                 \lesssim P^{1/2+\eps}.
\end{equation}
We used the bounded total areas. All weighted measures here vanish
on the zero set of the weight, regardless of any singular part of
the original convolution.

In particular for $\|f\|_2,\|g\|_2\le1$ with one input supported
on a set of area at most $b$,
\begin{equation}\label{eq:support}
 \big\||\rho|^{1-\eps} (|f|\sigma_1*|g|\sigma_2)\big\|_2
     \lesssim b^{\eps/2} .
\end{equation}
Indeed on $A_j=\{2^{j-1}<|f|\le2^j\}$ we have
$|A_j|\lesssim\min(1,2^{-2j})$ and therefore
$\sum_j 2^j|A_j|^{1/2+\eps/2}\lesssim1$.
Extract the factor $b^{\eps/2}$ on the restricted side in
\eqref{eq:positive}, then sum both level decompositions by
positivity. This argument also gives the unrestricted bound
by taking $b$ to be the total area.

\subsection{Contact forced by small patches}
If $|\rho|\ge s/2$ on the sum of the two input sets and this sum
is contained in a region of volume $V_0$, \eqref{eq:positive}
and Cauchy--Schwarz give
\begin{equation}\label{eq:volume}
                V_0\gtrsim s^{2-2\eps} P^{1-2\eps}.
\end{equation}
Fix small $s>0$ and consider the compact set $\mathcal K_s$ of
pairs at distance at least $s$ from the respective boundaries
and with $|\rho(x_1+x_2)|\ge s$. The same discussion applies to
the unweighted local problem by taking the cutoff equal to one
on the sum of the patches.

\begin{lemma}\label{lem:jets}
There is an integer $M\ge2$ and there are constants $c,A>0$ such
that on $\mathcal K_s$
\begin{align}
 \max_{2\le j\le M}\|D^j h_i(0)\|&\ge c s^A\quad (i=1,2),\label{eq:each}\\
 \max_{\substack{i=1,2\\2\le j\le M}}\|D^j(h_i|_V)(0)\|
          &\ge c s^A\label{eq:both}
\end{align}
for every $(d-2)$-plane $V$ in the intersection of the tangent
spaces. In $d=3$ we also have $|n_1\wedge n_2|\ge c s^A$.
\end{lemma}
\begin{proof}
Take $t=c_0 s^L$, with $L$ sufficiently large and $c_0$ sufficiently
small. Patches of radius $O(t)$ about the two points lie within
the surfaces and satisfy the lower bound on $|\rho|$ in
\eqref{eq:volume}. Write $w=t^M$, choosing $M$ first so that
$$
 2\eps(2d-3+M)>d-2,\quad
 2\eps(2d-4+2M)>d-2 .
$$

If the derivatives on the first side in \eqref{eq:each} all have
norm smaller than $t^M$, Taylor's formula places its graph over
a ball of radius $t$ in a slab of thickness $O(w)$ normal to $n_1$.
Project a patch of radius $t$ on the second side onto the same
normal. The projected interval has length $O(t)$, so a subinterval
of length $w$ captures area at least $c t^{d-2} w$.
These choices give
$$
            P\gtrsim t^{2d-3} w,\quad V_0\lesssim t^{d-1}w.
$$
Thus $t^{2\eps(2d-3+M)-(d-2)}\gtrsim s^{2-2\eps}$, impossible
for our choice of $L,c_0$. The argument applies to either side
and requires no separation of the normals.

If all derivatives in \eqref{eq:both} have norm smaller than
$t^M$, take on each side the graph over the product of a ball
of radius $t$ in $V$ and an interval of length $w$ in the
remaining tangent direction. Taylor's formula on $V$ and the
bounded slope put each graph within $O(w)$ of a translate of $V$.
We now have $P\gtrsim t^{2d-4}w^2$ and $V_0\lesssim t^{d-2}w^2$.
The second choice of exponent gives the same contradiction.

Finally if $d=3$ and $|n_1\wedge n_2|\le t$, two graph discs
of radius $t$ have sum in a box with sides $O(t),O(t),O(t^2)$.
Since $P\sim t^4$, \eqref{eq:volume} forces
$t^{8\eps}\gtrsim s^{2-2\eps}$, again a contradiction.
\end{proof}

This proves the necessary conditions in Theorem~\ref{th:local}:
apply the lemma at the given points on compact subpatches in
the neighbourhoods of \eqref{eq:local}. We turn to sufficiency.

\section{Three transverse pieces}\label{sec:three}
\subsection{Quantitative assumptions}
Fix $M\ge2$ and $0<\tau<1/2$. At a pair of centres assume
\begin{equation}\label{eq:hyp}
 |n_1\wedge n_2|\ge\tau,\quad
 \max_{2\le j\le M}\|D^j h_i(0)\|\ge\tau\quad(i=1,2),\quad
 \max_{i,\,2\le j\le M}\|D^j(h_i|_V)(0)\|\ge\tau .
\end{equation}
Here $V$ is the intersection of the tangent spaces. We will prove
the following estimate with polynomial dependence on $\tau^{-1}$.

\begin{proposition}\label{prop:local}
There exists $1<p_0<2$ depending only on $M,d$ such that
\eqref{eq:hyp} implies \eqref{eq:local} at $p_0$ with constant
$C\tau^{-C}$ on patches of radius $c\tau^C$ about the centres.
The constants can be taken uniform on fixed compact smooth
hypersurfaces.
\end{proposition}

In the proof we work in slightly larger graph charts, within
which all inequalities in \eqref{eq:hyp} persist with $\tau/2$.
A radius $c\tau^C$ suffices. Indeed the jets of the tangent graphs
depend smoothly on the point, and the projection onto the
intersection of the tangent spaces is given using the inverse
of the Gram matrix of the two normals, whose determinant is
at least $\tau^2$ at the central pair. The same reasoning applies
to smooth extensions of boundary charts.

\subsection{Decay on each patch}
Absorb area densities into the inputs in a graph parametrization
$\Sigma$. For a smooth amplitude $\chi$ compactly supported in
one of the enlarged patches,
\begin{equation}\label{eq:decay}
 \left|\int e^{-2\pi i X\cdot\Sigma(u)}\chi(u)\,du\right|
        \lesssim \tau^{-C}\|\chi\|_{C^1}(1+|X|)^{-1/M}.
\end{equation}
By polarization there is a unit tangent direction in which
some derivative of order $j\in[2,M]$ of the graph function
has magnitude at least $c\tau$ at the centre and half that
bound on the patch. When $X$ is close to the normal line,
use the one-dimensional van der Corput estimate in this direction
and integrate the other variables. Away from the normal line
use a first order integration by parts in a tangential direction.
The slopes on the patch are small. This proves \eqref{eq:decay}.

Fix $Q>2dM$. Applying \eqref{eq:decay} with a smooth majorant
cutoff which is one on the patch, we have
\begin{equation}\label{eq:linear}
                      \|E_i f\|_Q\lesssim \tau^{-C}\|f\|_2 .
\end{equation}
Indeed the convolution kernel of the extension composed with its
adjoint belongs to $L^{Q/2}$, so Young's inequality applies.
Derivatives of the cutoff cost at most a power of $\tau^{-1}$.

\subsection{The trilinear estimate}
Take three small parameter cubes on these patches, allowing the
same surface more than once, of side $\delta$ and with central
unit normals $n_1',n_2',n_3'$ satisfying
$|n_1'\wedge n_2'\wedge n_3'|\ge\gamma$. We assume
$0<\gamma\le1/2$, $\delta\le c\gamma^2$ and that fixed dilations
of the cubes remain in the enlarged charts. Write $F_j$ for the
three extensions with inputs of norm at most one.

\begin{lemma}\label{lem:three}
For every $\eta>0$,
\begin{equation}\label{eq:tri}
             \|F_1 F_2 F_3\|_{1+\eta}
                        \le C_\eta(\tau\delta\gamma)^{-C_\eta}.
\end{equation}
\end{lemma}
\begin{proof}
We give the details of the scale dependence and the passage from
local to global estimates. The local multilinear theorem of
Bennett, Carbery and Tao \cite[Theorem~1.16 and Section~5]{BCT},
also stated in \cite[Theorem~1.2]{Short}, with three inputs gives
for every $\eps>0$ and $R\ge1$
\begin{equation}\label{eq:bct}
       \int_{B(Y,R)}|F_1F_2F_3|
          \le C_\eps(\delta\gamma)^{-C_\eps}R^\eps
\end{equation}
for unit inputs, also for fixed enlargements of the cubes.
Here the three-input case of (39) in the preprint of
\cite{BCT} has input exponent $2$ and $q=3$, so that
$q/3=1$ for the product. Its transversality condition concerns
all triples in the supports. To check this and the dependence
on the parameters, translate the frequency centres separately
to zero. Complete the three normals by an orthonormal basis of
their common orthogonal complement to form the columns of a matrix
$N$. Apply the same linear map $N^\top/\delta$ to each surface.
The central normals become the first three coordinate directions.
After dividing the original parameters by $\delta$, projection onto
the new tangent plane has a linear part with smallest singular value
at least $c\gamma$ and a $C^2$ error of size $O(\delta)$, on a
bounded box. The projected map is injective and its inverse has
first and second derivatives $O(\gamma^{-1})$ and
$O(\delta\gamma^{-3})$. The height before inverting has zero
linear part and derivatives $O(\delta)$. The new graphs thus have
slopes $O(\delta/\gamma)$ and second derivatives
$O(\delta/\gamma^2+\delta^2/\gamma^3)$. These satisfy the uniform
smoothness and transversality assumptions of \cite{BCT}. The
Jacobians and the enclosing radius in physical space cost only
powers of $(\delta\gamma)^{-1}$. Translation of the ball is
absorbed by modulation. This proves \eqref{eq:bct}.

For multilinear removal of power losses under finite type
hypotheses see Bejenaru \cite[Theorem~1.1 and Corollary~1.2]{Removal}.
We include a sparse ball argument to keep polynomial control of
the constants in the geometric parameters. See also
\cite[Appendix]{Kim}.
For $0<\lambda<1$ consider the set where $|F_1F_2F_3|>\lambda$.
Each factor is at least $c\lambda$ in modulus there since the
other two are bounded. Each is also Lipschitz with uniform
constant. By \eqref{eq:linear} the set meets at most
$C\tau^{-C}\lambda^{-C}$ unit grid cubes. Indeed in a fixed
enlargement of every such cube the first factor has modulus at
least $c'\lambda$ on a ball of radius $c''\lambda$, with bounded
overlap of the enlargements. Take an integer $L$ larger than
the cube count and $2,\lambda^{-1},\tau^{-1},\delta^{-1},\gamma^{-1}$
with $L\lesssim(\lambda\tau\delta\gamma)^{-C}$.

Fix $\zeta>0$, an integer $J>4/\zeta$ and a sufficiently large
constant $A$ to be chosen below. Set $R_0=10d$ and
$R_{j+1}=(L R_j)^A$. At each cube centre the number of centres
in the concentric ball grows by a factor at most $L^{1/J}$ from
$R_j$ to $R_{j+1}$ for some $j<J$, by telescoping. Group the
centres by this $j$ and the dyadic size of the count at radius
$R_j$. In each group take a maximal $3R_j$-separated set.
Balls of radius $4R_j$ about its members cover the original
cubes of the group. Each chosen centre has at most $C L^{1/J}$
chosen neighbours within $R_{j+1}/2$. Indeed their disjoint
$R_j$-balls have comparable counts and lie in its $R_{j+1}$-ball.
Greedy colouring gives at most $C_\zeta L^\zeta$ families,
each with a common radius $R=4R_j$ and separation at least
$R_{j+1}/2$. Here we absorbed the logarithmic number of count
classes.

For one family and one input $f$, work in a fixed parameter box
with an orthonormal Fourier basis. Insert a smooth cutoff $\chi$
equal to one on the input cube, supported on its double, and
another $\chi'$ equal to one on the support of $\chi$ and supported
on a further fixed enlargement. Their derivatives of order $k$
are $O_k(\delta^{-k})$. At each chosen centre $Y$ expand
$$
                 e^{-2\pi iY\cdot\Sigma}\chi f
$$
in that basis, retaining modes of size at most $H=C_0(LR)^B$
with $B$ fixed sufficiently large. Write $\alpha_Y$ for the
coefficient vector. Multiply the retained expansion by $\chi'$
and apply extension at $X-Y$ for $X\in B(Y,R)$. The error
in approximating the original extension at $X$ is less than
$c\lambda/2$. Indeed the omitted Fourier tail of
$\chi'e^{-2\pi i(X-Y)\cdot\Sigma}$ has $\ell^2$ norm at most
$C_k (LR)^k H^{(d-1)/2-k}$ for $k>d$, so Parseval suffices.
Choose $B,C_0$ independently of the sparsity exponent $A$.

For each input,
\begin{equation}\label{eq:ortho}
                    \sum_Y\|\alpha_Y\|_2^2\lesssim1 .
\end{equation}

The diagonal blocks of the Gram matrix are bounded operators by
Parseval. Between distinct centres, \eqref{eq:decay} applied to
$|\chi|^2$ times a mode of frequency at most $2H$ bounds the
entries by $C(LH)^C |Y-Y'|^{-1/M}$. Each row has at most
$CLH^{d-1}$ such entries. Take $A$ sufficiently large, depending
only on these fixed powers, and use Schur's test. This proves
\eqref{eq:ortho}.

On the desired set inside each ball, the product of the three
retained extensions is at least $c_1\lambda$ in modulus. Apply
\eqref{eq:bct} on each ball to these extensions, with input norms
bounded by the respective $\|\alpha_Y\|_2$. The sum of the products
of the three norms is bounded by \eqref{eq:ortho} and H\"older.
Since $R\le L^{C_\zeta}$, we may take $\eps$ small enough that
$R^\eps\le L^\zeta$. Summing the families gives
$$
 |\{|F_1F_2F_3|>\lambda\}|
       \lesssim_\zeta (\delta\gamma)^{-C_\zeta}
                           \lambda^{-1} L^{2\zeta}.
$$
The power in the bound for $L$ is independent of $\zeta$.
Choose $\zeta$ so that the additional power of $\lambda^{-1}$
is smaller than $\eta/2$. Integration in $\lambda$ proves
\eqref{eq:tri}, using \eqref{eq:linear} and the trivial uniform
bounds for levels above one.
\end{proof}

\section{The fibres of addition}\label{sec:fibres}
\subsection{Normals near a two-plane}
For any two-plane $W$ through the origin, restrict both input
patches of \eqref{eq:hyp} to the regions
$$
           \dist(n_i(x),W)\le\beta,\quad i=1,2 ,
$$
where the normals are unit vectors. We prove that for
$0<\beta<c\tau^C$
\begin{equation}\label{eq:narrow}
 \|E_1 f\,E_2 g\|_2^2\lesssim
       \tau^{-C}\beta^{1/(M-1)}\|f\|_2^2\|g\|_2^2
\end{equation}
for all inputs on these regions.

The Jacobian of addition $(x,y)\mapsto x+y$ on the product is
$2^{(d-2)/2}|n_1(x)\wedge n_2(y)|$. Indeed the derivative times
its transpose is the sum of the two tangent projections.

It is bounded below by $c\tau$ on the patches. By coarea,
Cauchy--Schwarz along each fibre and Plancherel, it suffices to
bound uniformly the $(d-2)$-dimensional measure of the restricted
fibre at any sum $z$ by $C\tau^{-C}\beta^{1/(M-1)}$.
In detail, the square of the convolution density is bounded by
the fibre integral of the reciprocal Jacobian times the fibre
integral of $|f(x)g(y)|^2$ divided by the Jacobian. The integral
in $z$ of the second factor is $\|f\|_2^2\|g\|_2^2$.
Smooth inputs suffice by approximation, or the formula can be
used directly for nonnegative measurable inputs.

Write $V_0$ for the common tangent subspace at the original pair
of centres and $P_0$ for orthogonal projection onto $V_0$.
Parametrize a nonempty fibre by $x=X(u)$, $y=z-X(u)$ with
$P_0 X(u)=u$. With local defining functions $H_i$ of the two
graphs the equations are
$$
               H_1(x)=H_2(z-x)=0,\quad P_0x=u .
$$
Their derivative in $x$ has smallest singular value at least
$c\tau$. We may use a single inverse chart on the part of the
fibre at issue. Indeed on a ball of radius $c'\tau$ about a
solution the derivative differs from its value there by at most
$C c'\tau$. The contraction mapping theorem gives an inverse
on a ball of radius $c''\tau^2$ in the image and injectivity on
the original ball. The input patches may be taken much smaller
than both radii. We may work with extensions of the surfaces
when constructing the inverse. Implicit differentiation bounds
the derivatives of $X$ through order $M+1$ by $C\tau^{-C}$.
The first derivative is the inverse of $P_0$ restricted to the
current common tangent plane $V(u)$, and its norm is bounded
by an absolute constant after shrinking the patches.

At every relevant $u$, for some $2\le j\le M$ and a unit vector
$v\in V_0$,
\begin{equation}\label{eq:curve}
                      |D^j X(u)[v,\ldots,v]|\ge c\tau .
\end{equation}
Otherwise polarization bounds all derivatives of $X$ of orders
two through $M$ by $C_M c\tau$. At the current pair of points
rewrite $H_i$ as the height minus the graph in tangent coordinates.
Differentiate the two defining equations along $v$ to each
order $2\le l\le M$.

Except for the $l$th derivatives of the graph functions on
$\pm DX(u)v$, every term contains a derivative of $X$ of order
at least two. Thus all the pure derivatives along these vectors
have magnitude at most $C_M c\tau$. The vectors $DX(u)v$
parametrize directions in $V(u)$ with lengths comparable to one.
Polarization contradicts the last condition of \eqref{eq:hyp}
at the current points if $c$ is sufficiently small.

At a restricted point the span of the two normals is within
$C\beta/\tau$ of $W$ in projection norm. Indeed any unit vector
in the span has expansion coefficients of size $O(\tau^{-1})$
in the two normals. The distance between the orthogonal projections
onto two subspaces of the same dimension equals the largest distance
from a unit vector of one to the other. Consequently $P_0|_{W^\perp}$
is invertible if the restricted set is nonempty and
$$
        \|DX(u)-(P_0|_{W^\perp})^{-1}\|
                                      \lesssim \beta/\tau .
$$
Here all planes are graphs over $V_0$ with bounded slopes, on
which passing from a plane to its graph map is Lipschitz.

By \eqref{eq:curve} and the derivative bounds we may cover the
relevant parameter region by at most $C\tau^{-C}$ small balls
such that on each ball a fixed component of $DX(u)v$ has a
directional derivative of order $j-1$ along $v$ of magnitude at
least $c_1\tau$. Indeed choose the radii a sufficiently small
power of $\tau$ times a constant, with centres at relevant points,
using the extended chart. At restricted points this component is
within $C\beta/\tau$ of a fixed number. The one-dimensional
sublevel estimate on lines parallel to $v$, followed by Fubini,
bounds the measure on each ball by $C\tau^{-C}\beta^{1/(M-1)}$.
For a derivative of order $l$ the estimate follows by taking
$l+1$ points in the sublevel set with separations comparable
from below to its length and applying the mean value formula
for divided differences. The bounded graph slope now proves
\eqref{eq:narrow}.

\subsection{Proof of Proposition~\ref{prop:local}}
Normalize both inputs in $L^2$ and partition each parameter patch
into disjoint pieces in cubes of side $\delta=c\gamma^2$, where
$0<\gamma<c'\tau^A$ for a sufficiently large $A$.
We may use cubes from a regular grid with the charts extended
as above. At a point where the product is nonzero call a piece
significant if the modulus of its extension is at least the
modulus of its full extension divided by twice the number of
pieces on that side. Each side has a significant piece.

Suppose first that two significant pieces from one side and one
from the other have central normals with exterior product of
norm at least $\gamma$. Write their extensions as $F_1,F_2,F_3$,
with $F_3$ from the side represented only once, and write $U$
for the full extension on that side. Then
$$
      |E_1 f\,E_2 g|\le C\delta^{-C}|F_1 F_2 F_3|^{1/2}|U|^{1/2}.
$$
Choose $\eta>0$ so small that
$$
          \frac1{p_1}=\frac1{2(1+\eta)}+\frac1{2Q}>\frac12 .
$$
By Lemma~\ref{lem:three}, \eqref{eq:linear} and H\"older,
the $L^{p_1}$ norm on this region is at most $C(\tau\gamma)^{-C}$,
including the sum over all possible triples.

On the complementary region choose one significant piece on
each side. Their central normals have exterior product of norm at
least $\tau/2$. Take a maximal $\gamma$-separated net of two-planes
in the projection norm. Choose a plane $W$ of this net within
$\gamma$ of the span of the two normals.
Every significant central normal lies within $C\gamma/\tau$
of $W$, since its distance to the span is the volume of the
three normals divided by the area of the first two.
For each plane keep all pieces on each side with central normals
in that range and denote the corresponding inputs by $f_W,g_W$.
The discarded extensions on each side sum in modulus to at most
half the modulus of the full extension. Thus on this region
$$
        |E_1 f\,E_2 g|^2\le16\sum_W |E_1 f_W\,E_2 g_W|^2 .
$$
Actual normals on each retained piece satisfy the same distance
bound with an enlarged constant.

For any fixed pair of pieces the eligible $W$ are within
$C\gamma/\tau^2$ of the plane of their central normals, by the
same comparison of planes used above. There are at most
$C_d\tau^{-4(d-2)}$ such net points, by packing in bounded
graph coordinates on the Grassmannian of dimension $2(d-2)$.
Hence, by disjointness on the input side,
$\sum_W\|f_W\|_2^2\|g_W\|_2^2\lesssim\tau^{-4(d-2)}$.
The squared $L^2$ norm on this second region is therefore at most
$C\tau^{-C}\gamma^{1/(M-1)}$ by \eqref{eq:narrow}.

For a level $0<\lambda<1$ choose
$\gamma=c'\tau^A\lambda^\alpha$.
The sum of the distribution bounds is at most
$$
 C\tau^{-C'}\left(\lambda^{-p_1-C\alpha}
                       +\lambda^{-2+\alpha/(M-1)}\right).
$$
We can choose $\alpha>0$ so small that both exponents of
$\lambda^{-1}$ are strictly below two. All powers here are
determined by $d,M$ once the auxiliary exponents have been
fixed in terms of them. Integrate at a fixed $p_0$ strictly
between the larger exponent and two, using \eqref{eq:linear}
and the uniform bound at high levels. This proves
Proposition~\ref{prop:local} and completes Theorem~\ref{th:local}.

\section{The position of the cutoff on the cone}\label{sec:cone}
\subsection{Cutoffs approaching a closed set}
Let $Z$ be a nonempty closed set in $\R^3$ and put
$r(z)=\min(1,\dist(z,Z))$. For $0<\delta<1/8$ take a smooth
$\rho_\delta$ zero on $r\le\delta$ and one on $r\ge2\delta$,
with $C^4$ norm at most $C\delta^{-C}$ near the sum set.
For example mollify the indicator of $r>3\delta/2$ at scale
$\delta/4$. We can always multiply by a fixed compact cutoff
equal to one near the sum set.

\begin{corollary}\label{cor:uniform}
In dimension three the following assertions are equivalent.
\begin{enumerate}
\item For every pair of compact subsets of the interiors there
are $1<p<2$ and $C$ such that data supported there satisfy
$$
 \|T_{\rho_\delta}(f,g)\|_p\le C\delta^{-C}\|f\|_2\|g\|_2
$$
for every $\delta$ in the indicated range.
\item For every such pair of subsets there are $M\ge2$ and
$c,A>0$ for which \eqref{eq:hyp} holds at every pair of points
with $r(x_1+x_2)>0$, with $\tau=c\,r(x_1+x_2)^A$.
\end{enumerate}
\end{corollary}
\begin{proof}
Assume the first assertion and enlarge both compact subsets
slightly inside the interiors. At a given pair put
$r_0=r(x_1+x_2)>0$ and $\delta=r_0/16$. All sums from patches
of radius $t=c_0 r_0^L$ have cutoff one for $L\ge1$ and $c_0$
small. The enlarged subsets and their exponent $p$ stay fixed.
For sets in these patches with positive product of areas $P$
and sum contained in a set of volume $V_0$, inverse
Hausdorff--Young and H\"older give
$$
 P\le C r_0^{-C}\sqrt P\,V_0^{1/p},
 \quad\text{hence}\quad V_0\ge c r_0^{C'} P^{p/2}.
$$
This is the volume inequality used in Lemma~\ref{lem:jets},
with $1-2\eps=p/2$ and a fixed power of $r_0$ in place of
$s^{2-2\eps}$. Choose $M$ as in that proof and then $L$ so
large that the three strictly positive powers of $t$ there
give powers of $r_0$ greater than $C'$. Taking $c_0$ small
handles $r_0$ near one as well. The same three patch tests
give the second assertion with $A=LM$.

Conversely, partition the compact subsets into pieces of diameter
at most $c'\delta^{C'}$, where $C'$ is sufficiently large.
For any pair on which the multiplier is nonzero somewhere choose
a pair of points with $r\ge\delta$. Proposition~\ref{prop:local}
applies with $\tau=c\delta^A$ and a common $p_0<2$.
A regular grid gives only polynomially many pieces. The Fourier
$L^1$ cost of the cutoff is polynomial by four integrations by
parts on a fixed compact set. Summing proves the first assertion.
\end{proof}

\subsection{The truncated cone}
Consider the cone $\Gamma=\{(\xi,|\xi|):\xi\in\R^2\}$ and its
part parametrized by $x=(r\cos t,r\sin t,r)$ with $1\le r\le2$.
Suppose that $\rho_\eps$ vanishes within distance $\eps$ of
$\Gamma$, where $0<\eps<1/2$. On a fixed compact neighbourhood
of the sum set assume $\|\rho_\eps\|_{C^4}\le C\eps^{-C}$.
We show that
\begin{equation}\label{eq:cone}
 \|T_{\rho_\eps}(f,g)\|_{p_0}
 \le C\eps^{-C}\|f\|_2\|g\|_2
\end{equation}
for one $p_0<2$ independent of $\eps$. We can first multiply
$\rho_\eps$ by a fixed smooth compactly supported function equal
to one near the sum set. The resulting Fourier transform has
$L^1$ norm at most $C\eps^{-C}$ by four integrations by parts.

For two points with angular distance $\theta\in[0,\pi]$, put
$z=r_1 e^{it_1}+r_2 e^{it_2}$. The vertical distance to the cone is
$$
 r_1+r_2-|z|=\frac{4r_1r_2\sin^2(\theta/2)}
                         {r_1+r_2+|z|}.
$$
Where the cutoff is nonzero this is at least $\eps$, so
$\sin^2(\theta/2)\gtrsim\eps$. Rotate the angles to
$\pm\theta/2$ and put $a=\cos(\theta/2)$, $b=\sin(\theta/2)$.
The two unit normals $(a,\pm b,-1)/\sqrt2$ have wedge of norm
$b\sqrt{1+a^2}$. A common unit tangent is
$(1,0,a)/\sqrt{1+a^2}$. Its component in the angular direction
has magnitude $b/\sqrt{1+a^2}$, so the absolute normal curvature
in that direction of common tangency on the $i$th surface is
$$
                 \frac{b^2}{\sqrt2\,r_i(1+a^2)}.
$$
Thus \eqref{eq:hyp} holds with $M=2$ and $\tau=c\eps$.
Partition both inputs into patches of sufficiently small radius
$c'\eps^{C'}$. For each pair meeting the support condition take
such a meeting pair as centres in Proposition~\ref{prop:local}.
There are only polynomially many pairs. Convolving each product
with $\widehat{\rho_\eps}$ and summing proves \eqref{eq:cone}.

For comparison, multiplication \emph{after} the transform gives
$\rho_\eps E_1 f\,E_2 g$. For any fixed $\rho_\eps\in L^p$, every
pair of finite-area surfaces admits a bound immediately from the sup norms of the two extensions
and the $L^p$ norm of the multiplier. If instead the multiplier is
one whenever $\dist(X,\Gamma)\ge R$ for some fixed $R>0$, even the
diagonal bound fails for $1\le p<2$. Indeed the $L^2$-normalized
indicator of $|t|\le h$ has extension of magnitude at least
$c h^{1/2}$ on
$$
 |X_1+X_3|\le c,\quad |X_2|\le c/h,\quad |X_1|\le c/h^2.
$$
This follows by bounding the variation of the phase there.
Modulation translates this entire box into the lower half-space
at arbitrarily large distance from the cone. Its volume is
comparable to $h^{-3}$, so the norm of the square is at least
$c h^{1-3/p}$. These alternatives explain the importance of the
order of the operations in \eqref{eq:op}. In particular,
vanishing in a neighbourhood of the cone alone cannot give the
post-transform inequality, since a smooth function vanishing
there can be one at distance at least $R$.

\section{Arbitrary cutoffs}\label{sec:global}
\subsection{Pairs with nearly parallel normals}
It remains to prove sufficiency in Theorem~\ref{th:global}.
Even where \eqref{eq:each} and \eqref{eq:both} hold, in dimensions
greater than three the cap test of Lemma~\ref{lem:jets} need
not separate the normals. We treat these pairs using
\eqref{eq:support}.

Assume both input norms are at most one.
For small $s>0$ discard the part of each input at distance less
than $s$ from the boundary, and replace the cutoff by
$\rho_s=\rho\chi(|\rho|^2/s^2)$, where $0\le\chi\le1$ is smooth,
zero up to one and one from four onwards.
The error has $L^2$ norm $O(s^{\eps/2})$ by Plancherel and
\eqref{eq:support}, since the boundary strips have area $O(s)$
and $|\rho-\rho_s|\lesssim s^\eps|\rho|^{1-\eps}$.
The remaining data can be restricted further to the respective
projections $\Omega_{i,s}$ of $\mathcal K_s$ without changing
the expression. If this set of pairs is empty we are done at this
scale.

Write $G_i$ for the unoriented Gauss map.
For every ball of radius $\theta$ in projective space we have
\begin{equation}\label{eq:gauss}
 |\{x\in\Omega_{i,s}:G_i(x)\in B(n,\theta)\}|
         \le C s^{-C}\theta^{1/(M-1)} .
\end{equation}
Indeed by \eqref{eq:each} and polarization, at each point a
directional derivative of the tangent graph of some order
$j\in[2,M]$ has size at least $cs^A$. This persists with half
the bound on a patch of radius a fixed power of $s$ times
a constant.

The first derivative in that direction is confined to an interval
of length $O(\theta)$ on the indicated preimage, since the
gradient of the graph is recovered smoothly from its normal.
Apply the sublevel estimate of Section~\ref{sec:fibres} to that
first derivative and sum over a covering by $O(s^{-C})$ patches.
This proves \eqref{eq:gauss}.

Choose $\theta=c s^B$ with $B$ so large that the right hand
side of \eqref{eq:gauss} is $O(s)$. Split the inputs into $f_a,g_b$
by assigning their normals to the closest members of a maximal
$\theta$-separated net in projective space, breaking ties measurably.
For pairs $a\sim b$ of net points within $10\theta$, the areas of
the individual supports are $O(s)$, and each point has a bounded
number of partners. Thus
$$
  \left\|\sum_{a\sim b}T_{\rho_s}(f_a,g_b)\right\|_2
   \lesssim s^{\eps/2}\sum_{a\sim b}\|f_a\|_2\|g_b\|_2
   \lesssim s^{\eps/2}
$$
by \eqref{eq:support} and Cauchy--Schwarz.
For the other pairs the normals are separated by at least a
constant times $\theta$, so every relevant pair of points
satisfies \eqref{eq:hyp} with $\tau=cs^C$ for some fixed power.

\subsection{Summation}
Subdivide the remaining inputs by spatial patches on the surfaces
of diameter a sufficiently small power scale $c s^{C'}$.
For each pair of subpatches meeting $\mathcal K_s$ at a pair
of points in the given normal classes, centre the estimate of
Proposition~\ref{prop:local} there. All data from the two subpatches
in these classes lie within the allowed neighbourhoods.
If there is no such pair the term is zero. The restrictions on
the inputs need no smoothness. Apply the unweighted estimate
and then convolve in physical space with $\widehat{\rho_s}$.
Its $L^1$ norm is at most $C s^{-C}$ by finitely many derivatives
and fixed support. Summing the polynomial number of terms yields
an $L^{p_0}$ bound of $C s^{-C}$ for their sum.

For $0<\lambda<1$ take $s=c\lambda^\beta$. The total distribution
bound is
$$
              C\big(\lambda^{-2+\epsilon\beta}
                             +\lambda^{-p_0-C\beta}\big).
$$
Choose $\beta>0$ sufficiently small. As before the trivial uniform
bound and integration establish a strong estimate strictly below
two. This finishes the proof of Theorem~\ref{th:global}.

\subsection{Testing only the target set}
We can eliminate the two input sets at the cost of a higher
moment. Given a Borel set $D$ of finite volume, define
$K_D(x,y)=|\rho(x+y)|\ind_D(x+y)$.

\begin{corollary}\label{cor:cycle}
The two conditions in Theorem~\ref{th:global} are equivalent
to the existence of an integer $m\ge2$ and $\delta>0$ such that,
with $x_{m+1}=x_1$,
$$
 \int_{S_1^m\times S_2^m}
 \prod_{j=1}^m K_D(x_j,y_j)K_D(x_{j+1},y_j)
 \,d\sigma_1^m\,d\sigma_2^m
                         \lesssim |D|^{m+\delta}
$$
for all such $D$.
\end{corollary}
\begin{proof}
Let $A_D:L^2(S_2)\to L^2(S_1)$ have kernel $K_D$.
The displayed integral is the sum of the $2m$th powers of
its singular values, by the trace formula for $(A_D^*A_D)^m$.
This identity also follows by writing the iterated integral
as the squared Hilbert--Schmidt norm of the appropriate alternating
product of $m$ factors. The estimate follows from the first condition
of Theorem~\ref{th:global} as follows. For nonnegative unit inputs
use inverse Hausdorff--Young and integrate the variation of the
weighted convolution on $D$. This gives
$\|A_D\|_{\rm op}\lesssim |D|^{1/p}$ by positivity.
The Hilbert--Schmidt norm is bounded independently of $D$.
Thus the sum is $O(|D|^{(2m-2)/p})$, which suffices for
$m>2/(2-p)$. Conversely the $2m$th root bounds the operator
norm. Test on two indicator functions to get \eqref{eq:test},
decreasing the gain if necessary and using the trivial bound
when $|D|\ge1$.
\end{proof}

\section{Sharp local exponents for cylinders}
Here a cylinder is locally the union of translates of a smooth
regular curve along a fixed direction transverse to the curve.
Pass to the quotient by that direction. The contact order of
the resulting plane curve with its tangent line is the first
nonzero nonlinear Taylor order of its graph in tangent
coordinates, with order infinity if all such derivatives vanish.

\begin{theorem}\label{th:cyl}
Let two cylinders in $\R^3$ be transverse at the chosen points.
Write $m,l$ for their contact orders, $g_1,g_2$ for their ruling
lines as directions and $V$ for the common tangent direction.
The local estimate \eqref{eq:local} holds exactly for $p\ge p_*$.
If either order is infinite or $g_1=g_2=V$, then $p_*=2$.
In the remaining cases
$$
 p_*=\frac{2N}{N+1},\quad
 N=\begin{cases}
       1+m+l,&g_1\ne V,\ g_2\ne V,\\
       1+m+ml,&g_1\ne V,\ g_2=V,\\
       1+l+ml,&g_1=V,\ g_2\ne V .
    \end{cases}
$$
\end{theorem}

For example two transverse parabolic cylinders have critical
exponents $5/3$, $7/4$ or $2$ depending on the ruling directions.
The same exponents apply to \eqref{eq:op} locally if $\rho$
is nonzero at the sum of the two points, by the localization
argument in the introduction.

\begin{proof}
With infinite order or a common ruling, Theorem~\ref{th:local}
excludes any gain below two. The $L^2$ bound follows from
the transverse fibre argument without the extra restriction
on normals. The $L^\infty$ bound is trivial, so it suffices
in the other cases to prove the estimate at $p_*$ and show
the matching obstruction.

We recall the elementary mixed norm estimate for a finite type
curve. If $|\phi^{(k)}|\ge c>0$, $k\ge2$, on a small interval,
then
\begin{equation}\label{eq:curveext}
 \left\|\int e^{-2\pi i(Xx+T\phi(x))} f(x)\,dx\right\|_{L_T^q L_X^u}
 \lesssim \|f\|_2,\quad
 \frac kq=\frac12-\frac1u,\quad 2<q,u<\infty ,
\end{equation}
for data supported in a fixed compact subinterval. Insert a smooth
cutoff equal to one on the support. For the extension composed
with its adjoint, the spatial convolution kernel at time difference
$t$ has supremum norm at most $C|t|^{-1/k}$ by van der Corput.
The $L^2$ operator bound is uniform by Plancherel. Interpolation
gives an $L^{u'}$ to $L^u$ norm at most $C|t|^{-2/q}$.
The one-dimensional Hardy--Littlewood--Sobolev inequality
in time and duality prove \eqref{eq:curveext}.

Translate the frequency centres separately to zero and make
a common linear change of coordinates. These operations preserve
the estimates up to fixed constants. If both rulings differ from
$V$, take a basis along $V,g_1,g_2$ in that order. This is a basis
by transversality. In these coordinates the surfaces have the form
$$
             (x,y,\phi(x)),\quad (w,\psi(w),z).
$$
The functions and their first derivatives vanish at zero, and the
first nonzero derivatives have orders $m,l$. We absorb smooth area
densities into the data. Write $X,Y,Z$ for the physical coordinates.
For $N=1+m+l$ choose
$$
             q=2N,\quad u=\frac{2N}{N-m},\quad v=\frac{2N}{N-l}.
$$
By transforming first in $y$, using \eqref{eq:curveext} at fixed
$Y$, and then Plancherel in $Y$, we have
$$
             \|E_1 f\|_{L_Y^2 L_Z^q L_X^u}\lesssim\|f\|_2 .
$$
For the other extension, Minkowski and the same argument in $z$
give
$$
       \|E_2 g\|_{L_Y^q L_Z^2 L_X^v}
       \le \|E_2 g\|_{L_Z^2 L_Y^q L_X^v}\lesssim\|g\|_2 .
$$
Since $1/2+1/q=1/u+1/v=1/p_*$, H\"older in the three
variables proves the estimate.

If $g_2=V$ and $g_1\ne V$, replace the third basis vector
by any vector in the second tangent plane outside $V$. We get
$$
             (x,y,\phi(x)),\quad (w,\psi(z),z).
$$
In this case the upper bound also holds for a second graph
$(w,\psi(w,z),z)$ with $|\partial_z^l\psi|\ge c$.
For $N=1+m+ml$ take
$$
 u=2N,\quad q=\frac{2N}{1+l},\quad v=\frac{2N}{N-l}.
$$
The same first estimate holds since $m/q=1/2-1/u$.
On the other graph use Plancherel in $X$ to write
$$
 \|E_2g(\cdot,Y,Z)\|_{L_X^2}
     =\left\|\int e^{-2\pi i(Zz+Y\psi(w,z))}
                      g(w,z)\,dz\right\|_{L_w^2}.
$$

Take $L_Y^u L_Z^v$ norms and bring $L_w^2$ outside by
Minkowski. For fixed $w$ use \eqref{eq:curveext}, since
$l/u=1/2-1/v$. Thus $\|E_2g\|_{L_Y^u L_Z^v L_X^2}\lesssim\|g\|_2$.
The identity $1/2+1/u=1/q+1/v=1/p_*$ gives the endpoint.
Exchange the two surfaces for the remaining case.

To see sharpness for the cylinders let $b=l$ in the first
case and $b=ml$ in the second. For small $\delta$ use the boxes
$$
 |x|\le\delta,\quad |y|\le\delta^b,\quad
 |w|\le\delta,\quad |z|\le\delta^m
$$
on the respective patches. Both images lie in a frequency box
of side lengths $O(\delta),O(\delta^b),O(\delta^m)$ by Taylor's
formula. For normalized nonnegative indicators the product is
at least $c\delta^{(2+b+m)/2}$ on the reciprocal box reduced by
a small constant factor, since the phases there have small
variation. This box has volume comparable to $\delta^{-N}$,
where $N=1+b+m$. Thus $(N+1)/2-N/p\ge0$ is necessary.
This proves Theorem~\ref{th:cyl}.
\end{proof}

\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\begingroup\small\raggedright

\endgroup

\begin{thebibliography}{99}
\bibitem{BCT} J. Bennett, A. Carbery and T. Tao, On the multilinear
restriction and Kakeya conjectures, \textit{Acta Math.} \textbf{196}
(2006), 261--302.
\href{https://arxiv.org/abs/math/0509262v1}{Preprint version}.
\vspace{-0.3cm}
\bibitem{Be} I. Bejenaru, Optimal bilinear restriction estimates for
general hypersurfaces and the role of the shape operator,
\textit{Int. Math. Res. Not. IMRN} (2017), no.~23, 7109--7147.
\vspace{-0.3cm}
\bibitem{Short} I. Bejenaru, The multilinear restriction estimate:
a short proof and a refinement, \textit{Math. Res. Lett.}
\textbf{24} (2017), 1585--1603.
\vspace{-0.3cm}
\bibitem{Removal} I. Bejenaru, The multilinear restriction estimate:
almost optimality and localization, \textit{Math. Res. Lett.}
\textbf{29} (2022), 599--630.
\vspace{-0.3cm}
\bibitem{BC} I. Bejenaru and T. Chan, The $(n-1)$-linear restriction
estimate in $\mathbb R^n$ with degenerate curvature,
\href{https://arxiv.org/abs/2610.20909v1}{arXiv:2610.20909v1} (2026).
\vspace{-0.3cm}
\bibitem{Bo} J. Bourgain, Estimates for cone multipliers, in
\href{https://doi.org/10.1007/978-3-0348-9090-8_5}{\textit{Geometric Aspects of Functional Analysis}}
(J. Lindenstrauss and V. Milman, eds.), Oper. Theory Adv. Appl.
\textbf{77}, Birkh\"auser, Basel, 1995, 41--60.
\vspace{-0.3cm}
\bibitem{BoPre} J. Bourgain, Estimates for cone multipliers,
\href{https://archives.ihes.fr/files/original/8d8c1247a5eb262371d1e6c932f45eba.pdf}{preprint IHES/M/93/52}, September 1993.
\vspace{-0.3cm}
\bibitem{BMV} S. Buschenhenke, D. M\"uller and A. Vargas,
A Fourier restriction theorem for a two-dimensional surface of
finite type, \textit{Anal. PDE} \textbf{10} (2017), 817--891.
\vspace{-0.3cm}
\bibitem{Ca} T. Candy, Multi-scale bilinear restriction estimates
for general phases, \textit{Math. Ann.} \textbf{375} (2019), 777--843.
\vspace{-0.3cm}
\bibitem{Kim} J. Kim, Some remarks on Fourier restriction estimates,
\href{https://arxiv.org/abs/1702.01231v2}{arXiv:1702.01231v2} (2017).
\vspace{-0.3cm}
\bibitem{Tao} T. Tao, Endpoint bilinear restriction theorems for
the cone, and some sharp null form estimates,
\textit{Math. Z.} \textbf{238} (2001), 215--268.
\vspace{-0.3cm}
\bibitem{Wo} T. Wolff, A sharp bilinear cone restriction estimate,
\textit{Ann. of Math.} (2) \textbf{153} (2001), 661--698.
\end{thebibliography}
\end{document}